%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{A complete random heat-trace expansion for the planar Anderson Hamiltonian}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}

%% file: abstract.tex
Gaudreau Lamarre and Pan ask for successively smaller random terms in the planar Anderson heat trace and for their joint law. We answer their question on every bounded open planar domain, allowing time-dependent terms as in their formulation. The Taylor degrees in noise strength occur in the order $2,1,4,3,6,5,\ldots$. Averaging a centered term over starting points supplies the extra decay that reverses each pair.

One white noise and deterministic kernels give the joint law across degrees and times. The series is almost surely asymptotic through all small times. At each fixed time it extends to an entire function of the coupling. On smooth domains we obtain a sharp iterated logarithm law for the boundary fluctuation in one spectrum. Observing heat content in the same noise as well determines the Euler characteristic.

%% file: manuscript.tex
\section{Why does the quadratic term come first?}

A heat trace counts paths that return to their starting point.
A path in a random medium may visit one patch many times.
As the duration $t$ shrinks, should the first visible effect of
the noise be linear in its strength?

For planar white noise, Gaudreau Lamarre and Pan~\cite{glp}
found a logarithm in the mean of the trace. It comes from the
\emph{quadratic} term. Their Open Problem 3.1 asks what follows
that logarithm, including the dependence between the random terms.
Here is the ordering for the trace after multiplication by $2\pi t$
and subtraction of the free reading. Put $L=|\log t|$.
\[
\begin{array}{rccccc}
\text{degree in noise strength} & 2 && 1 && 4\\
\text{size at short times} & tL & \longrightarrow & t
   & \longrightarrow & t^2L^2\\
\text{ratio to preceding size} && 1/L && tL^2 &
\end{array}
\]
Both ratios vanish. The same two ratios repeat at every pair of
degrees. The arrows compare orders of magnitude at fixed nonzero
coupling. Individual coefficients are random and depend on time.

To see why, start two short loops far apart. They rarely encounter
the same noise. A centered contribution therefore shrinks when we
average over starting points. A loop revisiting its own path can
contribute a mean, which survives that average. We quantify the
gain using intersections between two paths. Controlling it through
\emph{all} small times takes a second idea. We approximate in time
on each dyadic interval so that the cost of passing from one time
to the whole interval does not erase the logarithmic separation.

We use the normalization in Assumption~4.9 of~\cite{glp}.
The trace argument below does not require convergence of individual
eigenfunctions. For the mean self-intersection term we compare with~\cite[Lemma~5.9]{glp}.

\input{sections/claim}

The identical random term in (1) gives a second way into the
proof. For a smooth boundary, remove the exponential factors,
then subtract the area and the appropriate perimeter terms. At
order $t$ the two remaining coefficients have the following form,
with $\chi$ the Euler characteristic and $Z=-\kappa W(1_D)$.
\[
 \begin{aligned}
 \text{heat content}\quad &\pi\chi/2 + Z\\
 \text{heat trace}\quad &\pi\chi/3 + Z\\
 \text{difference}\quad &\pi\chi/6
 \end{aligned}
\]
Thus the geometry survives subtraction because we use
the same noise. Heat content needs additional spectral weights.
An eigenvalue list alone does not supply this second observation.

Our ingredients include the occupation kernels of Gu and Huang~\cite{gh},
the intersection estimates studied by Matsuda~\cite{mat} and the planar
moment asymptotics~\cite{glp,mass}. For broader operator constructions
see~\cite{mv}. The geometric and fluctuation applications connect with
heat content~\cite{bgs} and spatial averaging~\cite{by}. We first prove
the expansion, then ask what can be inferred from one realization.

\input{sections/proof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed the
arguments, compared them with prior work and drafted the manuscript.
A separate AI reader reconstructed the joint expansion, the continuous
time estimates, the boundary law and the analytic fluctuation limit.
The manuscript has not undergone external peer review or formal verification.

%% file: sections/claim.tex
Start with a bounded nonempty open set \(D\) in the plane. Write \(A=|D|\) and impose Dirichlet boundary conditions. Heat can be measured by counting closed paths, or by starting with one unit of heat per unit area and counting what remains. Use the normalizations

\[ R_\kappa^{\rm tr}(t)=2\pi t\,\operatorname{Tr}e^{-tH_\kappa},
 \quad R_\kappa^{\rm m}(t)=\langle 1,e^{-tH_\kappa}1\rangle ,
 \quad H_\kappa=-\tfrac12\Delta+\kappa W .\]

Here \(W\) is real spatial white noise on the plane. The last formula is formal. We follow \href{https://arxiv.org/pdf/2507.06186\#page=14}{Gaudreau Lamarre and Pan, Assumption 4.9}. In particular the approximants use \(W_\epsilon=p_{\epsilon/2}*W\) for the free heat kernel of \(\Delta/2\), with the scalar addition \(\kappa^2\log(1/\epsilon)/(2\pi)\). We construct the limit for each fixed \(\kappa>0\). No simultaneous operator construction at complex strengths is needed.

Both normalized readings tend to \(A\). Put

\[ h_{\rm tr}(t)=\frac{t\log t}{2\pi},\qquad
 h_{\rm m}(t)=\frac{t(\log t-1)}{2\pi}.\]

For either choice, our first conclusion is

\[ R_\kappa(t)=e^{\kappa^2h(t)}R_0(t)-\kappa t W(1_D)+o(t)
 \qquad\text{almost surely and in every finite }L^p.                \tag{1}\]

The same Gaussian occurs in both formulas. Keeping the actual free reading matters on rough domains. Its replacement by area inside the logarithmic correction could lose the stated accuracy.

%% file: sections/proof.tex
\section{A complete scale of random terms}\label{sec:1}

\href{https://arxiv.org/pdf/2507.06186\#page=10}{Open Problem 3.1} permits coefficients depending on time and asks for their joint distributions. The following terms are fixed by the noise Taylor degrees. None uses the unknown remainder as input.

\begin{statementblock}{Theorem}{expansion}{Joint expansion}

Write \(R_\kappa(t)=\sum_{n\ge0}\kappa^n A_n(t)\) using the kernels below. For fixed \(\kappa\) at small times the series converges absolutely almost surely and in every fixed finite \(L^p\), with the time threshold allowed to depend on \(p\). As \(t\downarrow0\) through all positive times,

\[ \frac{A_{2j}(t)}{h(t)^j}\longrightarrow\frac{A}{j!},\qquad
 \frac{A_{2j+1}(t)}{t h(t)^j}\longrightarrow-\frac{W(1_D)}{j!},
 \quad j\ge0 .                                                       \tag{2}\]

The limits hold simultaneously almost surely and separately in every finite \(L^p\). In particular the order of the terms of \(R_\kappa-R_0\) is

\[ 2,\ 1,\ 4,\ 3,\ 6,\ 5,\ldots .\]

Each successive term is little-oh of the previous one almost surely. After each finite cut the remainder equals the first omitted term plus little-oh of its deterministic scale. For the unnormalized trace divide each term by \(2\pi t\). Its first logarithmic term has leading coefficient \(\kappa^2 A/(4\pi^2)\), as in the original problem. The next term converges to \(-\kappa W(1_D)/(2\pi)\).

\end{statementblock}

\subsection{A joint law, including correlations between times}\label{a-joint-law-including-correlations-between-times}

For the trace take a Brownian bridge \(Z\) from \(x\) to \(x\) of duration \(t\). For mass take Brownian motion from \(x\). Use free paths and include \(S=1_{\{Z[0,t]\subset D\}}\). Define

\[ L_\epsilon=\int_0^t p_{\epsilon/2}(Z_s-\cdot)\,ds,\qquad
 J_\epsilon=\tfrac12\|L_\epsilon\|_2^2,\qquad
 \gamma_\epsilon=J_\epsilon-\mathbb E_Z J_\epsilon .\]

Center before killing. Let \(I_l\) denote the multiple Gaussian integral of a symmetric kernel with convention \(\mathbb E|I_l(f)|^2=l!\|f\|^2\), and \(I_0\) the identity. Define

\[ K_{l,k}(t)=\lim_{\epsilon\downarrow0}\int_D
       \mathbb E_Z[S\,\gamma_\epsilon^k L_\epsilon^{\otimes l}]\,dx ,
 \qquad
 B_n(t)=\sum_{l+2k=n}\frac{(-1)^l I_l(K_{l,k}(t))}{l! k!}.\]

The limits are in the kernel \(L^2\) spaces. Finally set

\[ A_n(t)=\sum_{j=0}^{\lfloor n/2\rfloor} \frac{h(t)^j}{j!}B_{n-2j}(t).     \tag{3}\]

Use \textbf{one} \(W\) in every integral. This specifies joint laws beyond just moments. For example, project all kernels onto the same first \(N\) vectors of an orthonormal basis and use the corresponding Hermite polynomials of \(N\) independent standard normals. The joint laws converge for every finite set of readings. The continuous versions constructed below then determine the process laws.

There is no pathwise square of an unregularized occupation density here. At positive smoothing expand the Gaussian exponential into its Wick powers, that is, the Hermite terms after removal of its Gaussian mean. The Feynman-Kac expression for the normalized reading at strength \(b\) becomes

\[ e^{b^2 h_\epsilon(t)}\int_D\mathbb E_Z
  \left[S e^{b^2\gamma_\epsilon}
       \sum_{l\ge0}\frac{(-b)^l}{l!}I_l(L_\epsilon^{\otimes l})\right]dx ,
 \qquad
 h_\epsilon=\mathbb E_Z J_\epsilon-\frac{t}{2\pi}\log(1/\epsilon).       \tag{4}\]

The series and the integrals at fixed smoothing are entire in \(b\) in \(L^2(W)\). Integrate \((t-r)/(2\pi(\epsilon+v(r)))\) from \(0\) to \(t\) for the mean of \(J_\epsilon\), with \(v(r)=r(1-r/t)\) for a bridge and \(v(r)=r\) for motion. This gives \(h_\epsilon\to h\) as stated, uniformly on compact time intervals away from zero. See also \href{https://arxiv.org/pdf/2507.06186\#page=17}{Lemma 5.9}.

\subsection{The estimates that allow every order}\label{the-estimates-that-allow-every-order}

For two independent free paths of either type, allowing different types let \(J_{12}=\langle L_\epsilon^1,L_{\epsilon'}^2\rangle\). For \(0<\epsilon,\epsilon'\le t\) we have, for some \(c>0\),

\[ \sup_{x,y}\mathbb E e^{c(J_{12}+|\gamma_\epsilon^1|+|\gamma_{\epsilon'}^2|)/t}
       \le C,\qquad
 \int_{D^2}\left(\mathbb E[(J_{12}/t)^2]\right)^{1/2}\,dx\,dy\le C_D t .                 \tag{5}\]

Moreover the mutual intersections and centered self-intersections converge in every finite moment as smoothing vanishes.

Here is a proof to specify the uniformity, including the sign of the exponential. Scale to time one. For independent motions, the \(m\)th moment of a mutual intersection is an integral over two time cubes. At ordered times \(s_i\) the joint position density has \(L^2\) norm at most \(C^m\prod (s_i-s_{i-1})^{-1/2}\), with \(s_0=0\), by independent increments. Permute the variables for each ordering. Pair the two densities by Cauchy-Schwarz, since spatial heat convolution is a contraction. The moment is bounded by

\[ C^m\left(\frac{m!}{\Gamma(1+m/2)}\right)^2\le C_1^m m!.\]

The same integrable majorant and strong continuity of convolution give convergence of mixed second moments, hence \(L^2\) convergence and then every finite moment. For independent bridges split each at halfway and reverse final halves. Each half has density at most two relative to free motion, and Hölder combines the four estimates. For one bridge and one motion split only the bridge.

For self-intersections of a motion partition the triangle \(s<u\) into dyadic rectangles, each joining the two halves of a dyadic interval. At generation \(j\) there are \(2^j\) independent centered terms of scale \(2^{-j}\) since each uses only increments within its interval. Reversing the first half about the join gives independent motions from the same origin. The preceding moment bound gives the centered sum at that generation an exponential moment generating function bounded by \(\exp(C a^2 2^{-j})\) at both signs of \(a\) for \(|a|2^{-j}\le c\). Thus its \(L^m\) norm is at most \(Cm2^{-j/2}\) by using \(a=\pm c'2^{j/2}\). Sum over \(j\) for convergence and a two-sided exponential moment. For a bridge split into four quarters. The within-quarter terms are controlled by absolute continuity of the increments. Each pair of quarters lies in a circular arc of length at most \(3/4\). Rotate the bridge increments, whose distribution is invariant under circular translation. The restriction has density at most four relative to Brownian increments. The cross term for motion is bounded by an intersection of adjacent pieces split between the quarters. Centering changes the bounds by at most a factor two. This proves the first estimate and the convergence. For the second estimate let \(R=|x-y|/\sqrt t\). Unless one displacement exceeds \(R\sqrt t/4\), the heat kernel bound at distance \(R\sqrt t/2\) gives \(J_{12}/t\le C e^{-c'R^2}\) for \(R\ge 2\), uniformly for the indicated smoothings. The exceptional probability is at most \(Ce^{-c'R^2}\) by Gaussian maximal bounds. Use the fourth moment there. Integrating the resulting Gaussian bound on the \(L^2\) norm in \(y\) costs \(O(t)\).

Pairing two candidate kernels against one another now proves their \(L^2\) convergence. The inner product of the occupation tensors is exactly \(J_{12}^l\). The limits of all mixed inner products agree by (5), including the survival indicators.

\subsection{A gain from averaging the starting point}\label{a-gain-from-averaging-the-starting-point}

Write \(F_\epsilon(b,t)\) for (4) with its first exponential removed. For \(|b|\le c_0/\sqrt t\) and sufficiently small \(c_0\), the two estimates we need are

\[ |\mathbb E_W F_\epsilon|\le C,\qquad
 \|F_\epsilon-\mathbb E_W F_\epsilon\|_{L^2(W)}\le C\sqrt t.           \tag{6}\]

Indeed the Gaussian covariance pairs two paths with the factor \(e^{|b|^2J_{12}}-1\). The other factors have modulus bounded by \(e^{|b|^2(|\gamma^1|+|\gamma^2|)}\). Use \(e^v-1\le v e^v\) for nonnegative \(v\) and Cauchy-Schwarz with (5). Thus two typical starting points contribute only when within order \(\sqrt t\) of one another. We use (6) on complex circles in \(b\).

Cauchy\textquotesingle s estimate gives

\[ |\mathbb E B_n(t)|\le C^{n+1}t^{n/2},\qquad
 \|B_n(t)-\mathbb E B_n(t)\|_2\le C^{n+1}t^{(n+1)/2}.              \tag{7}\]

The mean is zero for odd \(n\). Each term lies in Gaussian chaoses of degree at most \(n\), so the centered estimate in \(L^p\), \(p\ge2\), costs at most the additional factor \((p-1)^{n/2}\) by Gaussian hypercontractivity. The bounds are uniform before passage to the limit. They prove convergence of the series for small time and identify its sum with the smoothed limit in \(L^p\). Read the complex expressions with real and imaginary parts separately if needed.

\subsection{Constructing the semigroup from the same estimates}\label{constructing-the-semigroup-from-the-same-estimates}

For real coupling the small-time Hilbert-Schmidt convergence already appears in \href{https://arxiv.org/pdf/2507.06186v2\#page=26}{Gaudreau Lamarre and Pan, Lemma 6.3}. We include the calculation because its mixed version will handle complex couplings. This is useful in the presence of repeated eigenvalues. Compare \href{https://arxiv.org/abs/2211.01199}{Matsuda and van Zuijlen} for a much broader construction of singular Hamiltonians.

Write \(T_\epsilon(s)\) for the smoothed semigroup at the requested real coupling. For fixed sufficiently small \(s\) it is Cauchy in mean square Hilbert-Schmidt norm. Indeed \(\mathbb E\operatorname{Tr}(T_\epsilon(s)T_{\epsilon'}(s))\) is a free loop integral at time \(2s\), with the first half smoothed at \(\epsilon\) and the second at \(\epsilon'\). After Gaussian integration the exponent divided by \(\kappa^2\) is

\[ \sum_{i=1,2}\left(J_{\epsilon_i}^{(i)}
        -\frac{s}{2\pi}\log(1/\epsilon_i)\right)
       +\langle L_\epsilon^{(1)},L_{\epsilon'}^{(2)}\rangle .\]

The superscripts restrict to the two halves. For each half center by the free \textbf{motion} mean at time \(s\). The deterministic remainders converge by (4). The centered parts converge with exponential control by absolute continuity on half a bridge. For the cross term split into quarter pairs as in (5), with the mixed smoothing \((\epsilon+\epsilon')/2\). The limits are the same along all approaches to zero. Uniform integrability for small \(s\) therefore gives a common limit of the mixed trace, including equal smoothings. Expanding the squared distance proves the assertion.

Take the limits on dyadic times \(s\) below a fixed threshold, along a common almost surely convergent subsequence. They are compact nonnegative self-adjoint operators \(T(s)\) with \(T(s)=T(s/2)^2\). They have no common null space except zero. To see this, their unique positive square roots imply that as \(s\) decreases dyadically they converge strongly to the projection off that space. Yet for bounded real \(f\), \(\langle f,T(s)f\rangle\to\|f\|_2^2\) in probability. Indeed the mass proof (4)-(7) with the bounded path multiplier \(f(Z_0)f(Z_s)\) gives this convergence since the free semigroup converges strongly to the identity. A countable dense set gives the claim.

Fix one such dyadic \(s_0\). Functional calculus gives \(H_\kappa=-s_0^{-1}\log T(s_0)\), bounded below with compact resolvent. For any \(t>0\) use a dyadic \(s<t/2\). Positive powers \(T_\epsilon(s)^{t/s}\) converge in probability in trace norm to \(e^{-tH_\kappa}\). Indeed two factors converge in Hilbert-Schmidt norm and the remaining positive power converges in operator norm by continuous functional calculus on norm-bounded subsequences. This also gives norm resolvent convergence in probability by applying the resolvent function of the logarithm, extended by zero at zero. Thus the limit agrees with the specified spectral construction when available. Its readings are continuous for positive time and agree at each fixed small time with the series just obtained.

\subsection{Why the coupling series has no finite pathwise radius}\label{why-the-coupling-series-has-no-finite-pathwise-radius}

For each fixed \(t>0\) there is a version of each reading entire in the coupling. This stronger convergence statement does not assert finite moments at all strengths. Fix any disk \(|b|\le R\). Choose \(n\ge2\) so large that \(s=t/n\) has \(R^2s\) sufficiently small. At this \(s\), the smoothed semigroups are Cauchy in the Gaussian \(L^2\) space of Hilbert-Schmidt operators for each complex \(b\). Indeed the same mixed trace computation uses couplings \(b,\bar b\) on successive halves. The centered terms have coefficients \(b^2,\bar b^2\) and the cross term has coefficient \(|b|^2\), so exactly the previous majorant applies. The smoothed operators are holomorphic by bounded perturbation at each smoothing. Cauchy\textquotesingle s formula on the circle and dominated convergence give convergence in mean square of the supremum norm on each smaller disk. Taking the \(n\)th power gives a holomorphic trace class limit there almost surely along a subsequence. On real rational strengths it agrees with the preceding construction. Use this countable set and the identity theorem to glue increasing disks. For each other fixed real strength the same convergence in probability identifies the version.

For each fixed \(t\) the Taylor coefficients at zero are (3), since (4)-(7) apply in a sufficiently small coupling disk even at this \(t\) by scaling. This gives absolute convergence for \textbf{all} complex strengths at fixed time almost surely. The next proof handles a different quantifier, simultaneous asymptotic ordering as time varies.

\subsection{From individual times to all times}\label{from-individual-times-to-all-times}

It is important here to avoid a union bound over a power of \(1/t\). It would cost powers of \(|\log t|\) on the very scale that separates the odd terms. We use frequency in the \textbf{time variable} only for this step.

Take \(\tau=2^{-m}\), \(1\le s\le2\) and \(\epsilon\le\tau\). Consider \(F_\epsilon(u/\sqrt\tau,\tau s)\) as a function of \(s\), with \(u\) in a fixed small disk. Its Chebyshev coefficients \(d_k(u)\) on \([1,2]\) obey

\[ \|d_k(u)\|_2\le C\tau^{-C}e^{-c k}                               \tag{8}\]

on a smaller fixed disk, uniformly in the smoothing. Here is why complex time and complex coupling need never be controlled together.

For real \(u\) the unmodified spectral sum at complex \(s\) is bounded in modulus by the positive one at \(\operatorname{Re}s\), up to the bounded ratio \(|s|/\operatorname{Re}s\) for the trace. On a fixed small complex ellipse surrounding \([1,2]\) the deterministic correction is bounded by a power of \(1/\tau\) in either direction. Indeed the integral formula for the mean in (4) scales to

\[ \frac{t}{2\pi}\left(\int_0^1\frac{1-v}{\epsilon/t+g(v)}\,dv
                       -\log(1/\epsilon)\right)\]

for \(h_\epsilon\), where \(g(v)=v\) or \(v(1-v)\). Subtract \(1/(\epsilon/t+v)\) inside the integral. For the bridge the difference is \(-v(\epsilon/t)/[(\epsilon/t+v)(\epsilon/t+v(1-v))]\), bounded in the sector. The motion difference is bounded as well. This gives \(|h_\epsilon|\le C\tau(1+|\log\tau|)\) there. Use (6) at real time, taking \(\epsilon\le\tau/2\) from here on. Analyticity in \(s\) and the Chebyshev contour bound therefore give (8) for real \(u\).

For complex \(u\) on the original disk the coefficients are bounded in \(L^2\) by (6) on the real time interval. Apply the two-constants principle in each half disk to the scalar pairing with any unit \(L^2\) test. On the concentric half-radius disk the diameter has harmonic measure bounded below by a positive constant. The geometric decay on the diameter thus retains a fixed fraction of its exponent. Taking the supremum over tests proves (8).

Cauchy in \(u\) and passage to the limit now show that the \(k\)th time coefficient of \(Y_n(s)=\tau^{-n/2}(B_n(\tau s)-\mathbb E B_n(\tau s))\) has \(L^2\) norm at most \(C^{n+1}\tau^{-C}e^{-ck}\). The passage is justified by the kernel convergence, (7) and integration in \(s\). The resulting continuous version agrees at each fixed time, since the geometric tail is uniform already at positive smoothing. The same estimates without centering give continuous mean functions.

Truncate at degree \(L=\lceil C_0(m+1)\rceil\) with \(C_0\) large. The tail has \(L^p\) norm of its supremum at most \(C_p^{n+1}\tau\) by summing the bounds and hypercontractivity. The polynomial has supremum at most twice its maximum on \(O(L^2)\) equally spaced points by Markov\textquotesingle s polynomial inequality. At each point (7) and the tail estimate give \(L^p\) norm at most \(C_p^{n+1}\sqrt\tau\). Thus

\[ \left\|\sup_{1\le s\le2}|Y_n(s)|\right\|_p
       \le C_p^{n+1}(m+1)^{2/p}\sqrt\tau .\]

Take \(p=12\) and sum over \(n\) after multiplying by a sufficiently small geometric weight. Markov\textquotesingle s probability inequality and Borel-Cantelli yield, simultaneously for all \(n\) and sufficiently small \(t\),

\[ |B_n(t)-\mathbb E B_n(t)|
 \le C(\omega) C_2^{n+1}t^{(n+1)/2}\sqrt{1+|\log t|}.             \tag{9}\]

Patching adjacent intervals uses agreement on countably many endpoints. The series now converges locally uniformly at small times and agrees with the spectral observation by continuity from rational times.

\subsection{Why even a rough boundary gives the same Gaussian}\label{why-even-a-rough-boundary-gives-the-same-gaussian}

We need one improvement to (9). The first kernel is explicit. By loop rotation or the Markov property,

\[ B_1(t)=-tW(f_t),\quad
 f_t(x)=
 \begin{cases}
  2\pi t\,p^D_t(x,x)&\text{for the trace},\\
  \int_0^1 S_{vt}(x)S_{(1-v)t}(x)\,dv&\text{for mass},
 \end{cases}                                                       \tag{10}\]

where \(p^D\) is the killed heat kernel and \(S_u(x)=\Pr_x(\tau_D>u)\). Extend by zero. Both functions converge to \(1_D\) in \(L^2\) by interior convergence and domination by one. To conclude almost surely it suffices that their images have polynomial covering numbers in \(L^2\). Indeed the Gaussian entropy integral then gives a uniformly continuous version for the canonical distance. A monotone family between zero and \(1_D\) needs at most \(1+A/\eta^2\) steps of size \(\eta\) since squared increments sum to at most \(A\). This covers mass.

For the trace, \(f_t\) is a bridge survival probability and monotonicity in \(t\) need not be assumed. For \(0<a<1/4\) ignore tests of survival between times \(at\) and \((1-a)t\). By reversal and the density bound two on a half bridge, the error is at most \(4(S_{at}-S_{t/2})\). The first and reversed last pieces have joint law relative to two independent motions of duration \(at\) with density

\[ \frac{p_{(1-2a)t}(X_{at}-Y_{at})}{p_t(0)}.\]

Its \(L^1\) distance from one is at most \(2((1-2a)^{-1}-1)\) since its mean is one. Hence

\[ |f_t-S_{at}^2|\le C a+4(S_{at}-S_{t/2})\quad\text{on }D .\]

On a dyadic interval \([\tau,2\tau]\) the last difference is at most \(S_{a\tau}-S_\tau\). Summing the squared \(L^2\) norms of these upper bounds over dyadic intervals costs at most \(C A(1+|\log a|)\) by telescoping. Choose \(a\) a small constant times \(\eta\) depending on area. All but \(O_D(\eta^{-2}(1+|\log\eta|))\) intervals are covered to accuracy \(O(\eta)\) by the monotone family \(S_{at}^2\). Each remaining interval needs only \(O_D(1/\eta)\) points. In fact \(|t\partial_t f_t|\le C\) by the positive diagonal spectral expansion, using \(u e^{-u}\le C e^{-u/2}\) and free heat domination at half time. This proves the required entropy estimate. Apply continuity also at the limit point \(1_D\) to prove \(B_1(t)/t\to-W(1_D)\) almost surely.

\subsection{Ordering the series}\label{ordering-the-series}

It is useful to see the first two competitions inside (3). With \(h=h(t)\), expand

\[ \begin{aligned}
 A_1&=B_1, & A_2&=hB_0+B_2,\\
 A_3&=hB_1+B_3, & A_4&=\tfrac12 h^2 B_0+hB_2+B_4.
 \end{aligned}\]

The free term \(B_0=R_0\) tends to \(A\) and (10) makes \(B_1\) of order \(t\). Thus both comparisons turn on whether the terms farther to the right can compete with the first term in each sum.

In (3) the highest power of \(h\) now dominates at every degree. For even degree the other terms lose at least one logarithm by (7) and (9). For odd degree the loss is at least half a logarithm by (9) because all odd means vanish. This proves (2). For clarity put \(l=1+|\log t|\). The same estimates, summing the finite convolutions, give uniform bounds

\[ |A_{2j}|\le C(\omega) C_3^{j+1}(tl)^j,\qquad
 |A_{2j+1}|\le C(\omega) C_3^{j+1}t(tl)^j .\]

Use (10) for the first odd input. The bounds also hold in any fixed finite \(L^p\) with adjusted constants. Sum the geometric tails. An odd term is smaller than its paired even term by order \(1/l\), and the next even term is smaller than that odd term by order \(tl^2\). The first Gaussian is nonzero almost surely. This proves the asserted remainder comparison. Finally \(\mathbb E B_2=o(t)\) by centering of \(\gamma\) and vanishing free exit probability at each interior point, using (5) and scaling. Equation (9) gives \(B_2-\mathbb E B_2=o(t)\). This proves (1).

\section{Hearing holes with two measurements}\label{sec:2}

\begin{statementblock}{Corollary}{holes}{Hearing holes}

For a connected smooth bounded planar domain the two readings of one realization determine the number of holes almost surely, even if the noise strength is unknown.

\end{statementblock}

Write \(P\) for perimeter and \(\chi\) for Euler characteristic. The free Dirichlet coefficients in these units are

\[ \begin{aligned}
 R_0^{\rm tr}&=A-\sqrt{\pi/8}\,P\sqrt t+\pi\chi t/3+o(t),\\
 R_0^{\rm m}&=A-\sqrt{2/\pi}\,P\sqrt t+\pi\chi t/2+o(t).
 \end{aligned}\]

For the first see \href{https://arxiv.org/pdf/2507.06186\#page=9}{Gaudreau Lamarre and Pan, Section 3.1}. For the second use \href{https://arxiv.org/pdf/0803.0675\#page=3}{van den Berg, Gilkey and Seeley, Theorem 1.3(1)} with constant data at time \(t/2\), and integrate the signed curvature to get \(2\pi\chi\).

Read \(A,P\) successively from the trace, then read \(\kappa^2 A/(2\pi)\) as the coefficient of \(t\log t\) in the normalized trace. This is the existing recovery of area, perimeter and variance. Put \(D_i=e^{-\kappa^2 h_i}R_\kappa^i\) for \(i={\rm tr},{\rm m}\). Equation (1) gives

\[ \chi=\frac6\pi\lim_{t\downarrow0}
 \frac{D_{\rm m}-D_{\rm tr}
      +(\sqrt{2/\pi}-\sqrt{\pi/8})P\sqrt t}{t}.\]

The number of holes is \(1-\chi\). The same conclusion holds if both operators are shifted by the same unknown scalar, since this multiplies the difference by \(1+O(t)\). Independent noises would leave an order-\(t\) Gaussian in the difference. The heat content uses the spectral weights of the constant function, so this argument does not recover topology from one eigenvalue sequence alone. Equality of spectral \textbf{laws} would already give equality of the expected traces and hence of \(\chi\) for smooth domains by the earlier mean asymptotics.

\section{What one spectrum shows after the constant term}\label{sec:3}

The order-\(t\) coefficient in the normalized trace mixes geometry and a random shift. What comes next is visible without separating them. Suppose the boundary is smooth. Write \(J(t)=e^{-\kappa^2 h_{\rm tr}(t)}R^{\rm tr}_\kappa(t)\) in this section only and let

\[ b=\lim_{t\downarrow0}\frac{J(t)-A+\sqrt{\pi/8}\,P\sqrt t}{t},
 \quad Z(t)=J(t)-A+\sqrt{\pi/8}\,P\sqrt t-bt .\]

All subtractions are readings of the same eigenvalue list.

\begin{statementblock}{Theorem}{boundary}{Boundary law}

Almost surely

\[ \limsup_{t\downarrow0}\frac{\pm Z(t)}
 {t^{5/4}\sqrt{2\log\log(1/t)}}=\kappa\sqrt{P\sqrt\pi/4}.\]

Both signs attain the same limit superior. At any fixed sequence of times going to zero, \(t^{-5/4}Z(t)\) tends \textbf{in law} to a centered Gaussian of variance \(\kappa^2 P\sqrt\pi/4\).

\end{statementblock}

\textbf{Proof.} The smooth free expansion has error \(O(t^{3/2})\) through order \(t\). Also \(|\mathbb E B_2|\le Ct^{3/2}\), since \(\gamma\) is centered before killing and the square root of the exit probability is bounded by \(C\exp(-c\,\operatorname{dist}(x,\partial D)^2/t)\) by free bridge tails. Integrate this bound in a collar and use (5). Equations (7)-(10) now give

\[ Z(t)=\kappa t W(1_D-f_t)+O_\omega(t^{3/2}\sqrt{1+|\log t|}).\]

At distance \(r\) from a straight boundary, the missing bridge probability is \(e^{-2r^2/t}\) by reflection. Use this function in a fixed inner tubular collar and zero elsewhere, denoting the result by \(g_t\). Then \(\|1_D-f_t-g_t\|_2=O(\sqrt t\,|\log t|)\). Indeed except on a set of path probability \(O(t^3)\) the displacements stay below \(C\sqrt{t|\log t|}\). Within that radius the boundary graph differs from its tangent by at most \(C't|\log t|\), uniformly at the nearest boundary point. The half-plane formula, extended by one for negative starting distances, has Lipschitz constant \(O(t^{-1/2})\) in distance. Outside the collar both errors are exponentially small.

Here are details justifying uniform replacement inside \(W\). On \(2^{-m}\le t\le2^{1-m}\) the error kernel has norm \(O(m2^{-m/2})\) and bounded derivative in \(\log t\) in \(L^2\) by (10) and the diagonal bound following it. On a mesh of size \(2^{-m}\) Gaussian tails and a union bound give an almost sure bound \(O(m^{3/2}2^{-m/2})\) on the Gaussian errors for all large \(m\). On each successive bisection the maximum increment is \(O(\sqrt{m+j}\,2^{-m-j})\) at stage \(j\) by the same summable bound over \(m,j\). This proves the replacement even after division by \(t^{1/4}\).

Set \(u=\log(1/t)\) and \(X(u)=t^{-1/4}W(g_t)\). Collar integration shows that its variance tends to \(\sigma^2=P\int_0^\infty e^{-4r^2}dr=P\sqrt\pi/4\). Its defining kernel has uniformly bounded first and second \(u\) derivatives in \(L^2\) for large \(u\) by the same scaling. For the upper limit, a fixed mesh of size \(\delta\) gives \(\limsup |X(u)|/\sqrt{2\log u}\le\sigma\) on the mesh by Gaussian tails. On \([n,n+1]\), bisection of a unit mesh for the derivative gives \(\sup|X'|=O(\sqrt{\log n})\) almost surely, since the stage-\(j\) increments have standard deviation \(O(2^{-j})\) and maxima \(O(2^{-j}\sqrt{\log n+j})\). The continuous derivative constructed this way integrates to the process by the kernel identity. Send \(\delta\) to zero on a countable sequence.

For the lower limit keep only the band \(a\sqrt t<r<b'\sqrt t\) with \(0<a<b'<\infty\). Sample \(u=nL\) with \(L>2\log(b'/a)\). These bands are disjoint, so their Gaussian integrals are independent. The Gaussian lower tail and the second Borel-Cantelli lemma give both signed limit superiors equal to the limiting band standard deviation on this grid. The omitted part costs at most its limiting standard deviation by the grid upper bound. Let the bands exhaust the positive half-line along a countable sequence. This proves the law.

\section{Fluctuations below the common Gaussian}\label{sec:4}

The leading limits (2) involve only one random number. Do further independent fluctuations remain? The answer is yes. Remove the deterministic exponential and observe the entire response on the scale \(\kappa=u/\sqrt t\) near \(u=0\).

\begin{statementblock}{Theorem}{bulk}{Joint fluctuations}

For each type \(i\) form the random analytic function

\[ X_t^i(u)=t^{-1/2}\sum_{n\ge1}
   u^n t^{-n/2}(B_n^i(t)-\mathbb E B_n^i(t)).\]

On some fixed disk around zero the two functions converge jointly in law, uniformly on compact subsets, to centered Gaussian analytic functions real on the real axis. For two real arguments their covariance is

\[ A\int_{\mathbb R^2}
 \mathbb E\left[e^{u^2\gamma_1+v^2\gamma_2}
                   (e^{uv J_{12}}-1)\right]\,dz .                    \tag{11}\]

Use independent unit-time free paths of the indicated types from \(0,z\), with the limiting centered intersections of (5). The second Taylor coefficient has positive limiting variance and is independent of the limiting first one. Indeed its variance is \(A\int\mathbb E[J_{12}^2]\,dz/2>0\) for two paths of the same type, and the mixed linear-quadratic covariance is zero. The assertion concerns the analytic series. For each fixed \(t\) and each real \(u\) in the disk it gives the centered, rescaled operator reading at \(\kappa=u/\sqrt t\) after removal of the deterministic exponential. No assertion of simultaneous operator convergence for every \(u\) is required.

\end{statementblock}

\textbf{Proof.} Brownian scaling and spatial white noise scaling turn \(X_t\) in law into the centered integral of the unit-time local reading over \(D_R=RD\), divided by \(R=t^{-1/2}\). This follows first at positive smoothing with the scale \(\epsilon/t\), using the centered form of (4), and then by \(L^2\) convergence. The local reading at \(x\) is the integrand before integration in \(x\) with centered self-interaction and Wick exponential. It exists in \(L^2\) for small \(|u|\) by the two-path estimate at fixed starting points. One may take limits in the product of spatial Lebesgue and Gaussian measure on each bounded set. Its fourth moments are uniformly bounded on a smaller disk by the same coefficient argument and hypercontractivity.

Truncate each path to the event that its displacement stays below \(L\) throughout. The centered truncated readings on sets more than \(2L\) apart are independent. Indeed in the limit the kernels on each set depend only on the noise in its \(L\)-neighborhood. This follows by testing their occupation tensors off that neighborhood before taking the limit. The centered covariance at \(x,y\), also with arbitrary deterministic path restrictions, is bounded by \(C e^{-c|x-y|^2}\) by the proof of (5)-(6). If one restriction requires displacement at least \(L\), the bound gains \(C e^{-c'L^2}\) after decreasing \(c\), by Hölder and the maximal tail. Consequently truncation costs \(O(e^{-c''L^2})\) in \(L^2\) uniformly in \(R\) after division by \(R\).

For fixed \(L\) drop killing in the truncated integral. The change is supported in the inner boundary strip of width \(L\) in \(D_R\), of area \(o(R^2)\) by dominated convergence on \(D\). The covariance bound makes the normalized difference negligible. We now have a stationary field of finite dependence range. Its normalized covariance tends to \(A\) times the integral of its covariance kernel by translation continuity of \(1_D\) in \(L^1\).

For completeness take any real linear combination at finitely many real arguments. Tile a bounding square by squares of side \(R^{1/4}\) separated by gaps of width \(3L+1\). The discarded area is \(o(R^2)\) and costs \(o(1)\) in normalized variance. Integrals on the remaining squares intersected with \(D_R\) are independent. Jensen and the uniform fourth moment give a sum of fourth moments after normalization bounded by \(O(R^{-2}(R^{1/4})^6)=o(1)\). This proves the Gaussian limit by the triangular array theorem, including variance-zero directions by the second moment bound. Let \(L\) tend to infinity to get (11). Finally (7) bounds the expected absolute Taylor tails on each smaller disk by a geometric series uniformly in \(t\). This gives tightness and joint convergence of all fixed derivatives by analyticity. Values on a real interval determine the analytic law.

\section{Comparison and limits}\label{sec:5}

\href{https://arxiv.org/pdf/2507.06186\#page=3}{Gaudreau Lamarre and Pan, Theorem 1.3 and Remark 1.4} already identify the leading logarithm, its exponential in the mean and a variance bound. Their Open Problem 3.1 asks for successively smaller random terms and their joint distributions. The new proposal is (2)-(3) with simultaneous time control. Each term is a finite Gaussian polynomial chaos specified by deterministic path kernels. It can retain the boundary dependence of the free process at that time. This is not an expansion into time-independent local curvature invariants.

\href{https://arxiv.org/pdf/1711.07578\#page=6}{Gu and Huang, Theorem 1.1 and (2.5)} construct weighted occupation kernels for the whole-plane parabolic equation. \href{https://arxiv.org/pdf/2608.18834\#page=3}{Gaudreau Lamarre and Pan, Theorem 1.5 and (1.11)-(1.12)} obtain the leading standard deviation of mass and motivate a decomposition in coupling for a larger class of noises. We claim neither that variance nor the idea of expanding in coupling. For static planar white noise we identify all successive terms jointly for loops and open paths, control their remainders over continuous time, and separate the fluctuations in the boundary collar from those in the bulk.

The moment method is classical. Compare \href{https://www.math.umd.edu/~ygu7/papers/pam2.pdf}{Gu and Xu} for planar parabolic Anderson moments and \href{https://arxiv.org/pdf/2011.09180\#page=9}{Matsuda, Section 3} for intersection times of bridges. For spatial averages compare \href{https://arxiv.org/abs/2205.13105}{the time-independent heat equation central limit theorems}. Here the two-dimensional white noise needs subtraction, the starting paths include loops, and the limit records a common analytic response for trace and content. The fixed-time entire extension is pathwise. The moment estimates used for the expansion require short time at each fixed strength.